\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=454pt,textheight=650pt,top=70pt,headheight=24pt,headsep=12pt,footskip=30pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,bm}
\usepackage{mathpazo}
\usepackage[scaled=.93]{helvet}
\usepackage{microtype,xcolor,fancyhdr,enumitem,titlesec,needspace,xurl}
\definecolor{ink}{HTML}{1B2830}
\definecolor{ocean}{HTML}{274B5A}
\definecolor{slate}{HTML}{495F6B}
\usepackage[colorlinks=true,allcolors=ocean,bookmarksdepth=2,pdfauthor={Thomas Coverdale},
pdftitle={How much magnetic entropy can measurements miss?},pdfsubject={Statistical mechanics and mathematical physics},pdfkeywords={Gibbs measures, magnetic entropy, plaquette models, sampling, computability}]{hyperref}
\usepackage{bookmark}
\renewcommand{\headrule}{\hbox to\headwidth{\color{slate}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{opening}{\fancyhead{}\renewcommand{\headrule}{}}

\renewcommand{\subsectionmark}[1]{}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.45em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.45em}{}
\titlespacing*{\section}{0pt}{14pt plus 3pt minus 3pt}{5pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt minus 2pt}{3.5pt}
\newcommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\newcommand{\guide}[3]{\par\vspace{6pt}\noindent\hyperref[#1]{\textbf{#2}\hfill{\sffamily\footnotesize p.~\pageref*{#1}}}\par\nobreak\noindent #3\par}

\newcommand{\namedthm}[2]{\par\addvspace{7pt}\Needspace{3.5\baselineskip}\noindent\phantomsection\textbf{Theorem~#1}\if\relax\detokenize{#2}\relax\else\ (#2)\fi.\enspace\ignorespaces}

\newenvironment{claimbody}{\begingroup\itshape}{\par\endgroup\addvspace{5pt}}
\setlist{leftmargin=1.85em,topsep=4pt,itemsep=3pt,parsep=1pt}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\allowdisplaybreaks[2]
\newcommand*{\LeanReleaseURL}{https://github.com/thomasrcoverdale-debug/Physics-Lean/releases/download/v3.0.0/Magnetic-Entropy-Lean-v3.zip}
\newcommand{\LeanRelease}[1]{\ifx\LeanReleaseURL\empty\texttt{#1}\else\href{\LeanReleaseURL}{\texttt{#1}}\fi}
\begin{document}
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{2pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt}
\thispagestyle{opening}
\pdfbookmark[0]{How much magnetic entropy can measurements miss?}{title}
\begingroup
\centering\color{ink}
{\fontsize{18.7}{22.4}\selectfont\bfseries How much magnetic entropy can measurements miss?\par}
\vspace{7pt}
{\large Thomas Coverdale\par}
\endgroup
\vspace{17pt}
\begingroup
\leftskip=16pt\rightskip=16pt\parindent=0pt\parskip=3.5pt
\small
\textsc{Abstract.}\quad Fix \(L\ge1\) and integers \(0\le a<b\). Two finite-range planar magnets have identical joint sign laws on any \(L\) affine lines together with any \(a\) column classes modulo \(b\), at every positive temperature and uniform field. On cooling throughout a common field interval, their sign entropy densities can differ by almost \(1-a/b\) bits per site. This is sharp. Their full entropy densities agree, as do their torus counts by energy and individual column magnetizations.

A local sampling constraint gives a stricter asymptotic bound for individual sites than for large regions. At zero field and positive temperature, a binary model has independent fair signs on any \(L\) lines, yet a product on \(L+1\) specified columns detects the interaction.

We also fix the interaction and vary only a rational field. In one model the sign law converges on cooling, but choosing its entropy endpoint at prescribed midpoint fields decides halting. In another, the sign law converges throughout the control interval, yet the existence of finite classical or quantum memory for two adjacent rows is \(\Sigma^0_3\)-complete.\par
\endgroup
\vspace{10pt}
\begingroup
\parindent=0pt\parskip=3pt
\guide{sec:1}{Sharp entropy gaps}{Theorems 1 and 2 compare observers who can choose lines, columns, regions or individual sites.}
\guide{sec:2}{A local permutation}{A rearrangement preserves energy and column magnetizations. A common moment matrix bounds the gap for individual sites.}
\guide{sec:3}{A binary magnet at zero field}{Theorem 3 locates the threshold between \(L\) and \(L+1\) lines and gives the entropy at every temperature.}
\guide{sec:4}{What a rational field can encode}{The field controls an entropy limit, a four-spin expectation or finite memory on a strip.}
\endgroup
\vspace{11pt}
\noindent\textbf{\color{ocean}Lean formalization}\par\nobreak
\begingroup\small\parindent=0pt\parskip=3pt
Theorems 1--3 and the decision results in Section~4 have formal counterparts in Lean 4. The source build passed the audit of 625 proof modules and 12,991 declarations. Its only axioms are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The separate archive \LeanRelease{Magnetic-Entropy-Lean-v3.zip} contains the sources, theorem types and logs. See \hyperref[sec:lean]{page~\pageref*{sec:lean}} for the declaration guide and build instructions.
\par\noindent{\sffamily\scriptsize\color{slate}SHA-256}\quad{\ttfamily\footnotesize 8e612e1af27944205925ac855ba7e85950c23cfc29b13036101587b5ae06d5c5}\par
\endgroup
\vfill
\noindent\rule{.4\linewidth}{.4pt}\par\nobreak
\begingroup\footnotesize\noindent\hspace{1.6em}\textsc{AI use declaration.}\enspace
Thomas Coverdale directed the research through prompts. OpenAI's ChatGPT and Codex developed the mathematics, wrote the proofs and manuscript, produced the Lean formalization and reviewed the arguments and references. The author makes no claim of independent verification of the proofs or citations.\par\endgroup
\clearpage

\Needspace{6\baselineskip}\section{What can a spatial measurement determine?}\label{sec:1}\markright{What can a spatial measurement determine?}

Suppose an observer records all the magnetic spins on a horizontal line and a vertical line. Even the joint law of these two records can miss almost all the entropy per site. The same holds for any fixed number of lines of arbitrary slopes. We must fix that number before choosing the model, since sufficiently many lines cover any given finite pattern.

Our interactions on \(\mathbb Z^2\) are translation invariant and have finite range, finite local alphabets and no forbidden configurations. Only the sign \(S\in\{-1,1\}\) at each site couples to the uniform field, through \(-h\sum S\). All other coordinates are neutral. At inverse temperature \(\beta>0\) a Gibbs law assigns conditional weights proportional to \(\exp(-\beta E)\) in each finite region, counting all energy terms meeting it. We measure the Shannon entropy of the signs in bits per site,
\[
 h_{\rm mag}(\mu)=\lim_{N\to\infty}N^{-2}H_\mu(S_{[1,N]^2}).
\]
For stationary laws this limit is the infimum over \(N\) by tiling, hence upper semicontinuous under convergence of finite marginals. The full thermodynamic entropy also counts the neutral coordinates. We take infinite volume before cooling.

\namedthm{1}{Sharp entropy gap}\label{thm:1}\begin{claimbody}Fix integers \(L\ge1\), \(0\le a<b\), put \(\alpha=a/b\), and take \(\epsilon>0\). There are two models with nonnegative integer background energies and unique, exponentially clustering Gibbs laws at every \(\beta>0\) and \(h\in\mathbb R\) such that
\begin{enumerate}
\tightlist
\item
  the joint laws of the signs agree on the union of any \(L\) affine lines and any \(a\) residue classes of columns modulo \(b\),
\item
  on every rectangular torus the counts of configurations agree jointly by background energy and the magnetization of each individual column, and
\item
  on a common field interval \(|h|\le B/4\), for a positive integer \(B\), both sign laws converge on cooling. Their entropy densities converge to those of the limits, with difference greater than \(1-\alpha-\epsilon\).
\end{enumerate}\end{claimbody}

The pressures agree and are analytic at positive temperature. The full entropy densities agree as well. For the signs, \(1-\alpha\) is sharp. In a large square the observed columns have the same entropy in both laws, and by the chain rule the remaining sites add at most one bit each. The periodic restriction matters. Allowing every column set of asymptotic density \(\alpha\) would give equality on every finite pattern, since adding finitely many columns preserves that density.

\Needspace{4.5\baselineskip}\subsection{Selecting regions or individual sites}

A \textbf{graph} has the form \((x,f(x))\) or \((g(y),y)\) on an arbitrary integer domain. Every lattice section of a line is such a graph. For real \(0\le\alpha<1\), a \textbf{mask} of scale \(s\ge1\) occupies at most \(\lfloor\alpha s^2\rfloor\) sites in every translated \(s\) by \(s\) square. Write \(H_2\) for binary entropy in bits.

\namedthm{2}{Sampling}\label{thm:2}\begin{claimbody}Fix \(L\ge1\), \(0\le\alpha<1\) and \(\epsilon>0\). With the same thermodynamic and cooling conclusions as in \hyperref[thm:1]{Theorem~1}, the following pairs agree in joint sign law on each allowed set together with any \(L\) graphs.
\begin{itemize}
\tightlist
\item
  \textbf{Regions.} For every sufficiently large \(k\) and every positive integer \(s\), one pair depending on \(k,s\) works for all masks of any scale \(1\le t\le s\) made of whole \(k\) by \(k\) cells of any translated grid. It also works for masks of full rows or full columns at these scales and, for a prescribed representation \(\alpha=a/b\), for the periodic column sets of \hyperref[thm:1]{Theorem~1}. The gap exceeds \(1-\alpha-\epsilon\).
\item
  \textbf{Individual sites.} For each fixed \(s\) another pair works for every mask at scale \(s\). Its gap exceeds
  \[
        1-s^{-2}\log_2 D_s-\epsilon,\qquad
        D_s=\sum_{i=0}^{\lfloor\alpha s^2\rfloor}\binom{s^2}{i}.           \tag{1}\label{eq:1}
  \]
  The expression before subtracting \(\epsilon\) is positive for every finite \(s\). For \(\alpha<1/2\) it is at least \(1-H_2(\alpha)\) by the binomial bound.
\end{itemize}
\par\addvspace{4pt}\noindent\textbf{Converse.} Any two stationary binary laws agreeing on every mask at scale \(s\) satisfy
\[
                 |\Delta h_{\rm mag}|\le 1-H_2(\alpha/2)+o_{s\to\infty}(1). \tag{2}\label{eq:2}
\]
The error is uniform over the laws. For \(0<\alpha<1\) the limiting bound is strictly smaller than \(1-\alpha\) by strict concavity of \(H_2\).\end{claimbody}

For real \(\alpha\) even the whole-cell masks give a matching upper bound. For any positive integer \(t\) with \(kt\le s\), select \(k\lfloor\alpha t\rfloor\) consecutive columns in each period of \(kt\), aligned with the grid. A square of side \(kt\) sees each column residue exactly \(kt\) times, so the mask is allowed at that scale. The column bound gives
\[
 |\Delta h_{\rm mag}|\le 1-\lfloor\alpha t\rfloor/t < 1-\alpha+1/t .
\]
Taking \(t=\lfloor s/k\rfloor\) proves sharpness as \(k\) and \(s/k\) tend to infinity.

At \(\alpha=1/4\) the limiting regional supremum is \(0.75\) bits per site. For individual sites the lower bound before \(\epsilon\) is at least \(1-H_2(1/4)\simeq0.18872\), and the limiting upper bound is \(1-H_2(1/8)\simeq0.45644\). The exact optimum for individual sites remains open.

The observer may choose sites adaptively if the probes along each branch lie in an allowed set. Given the observer's independent random seed, a finite transcript specifies a cylinder event on its branch. Equality of these probabilities survives averaging over the seed and determines even an infinite record.

\Needspace{6\baselineskip}\section{Proof by a local permutation}\label{sec:2}\markright{Proof by a local permutation}

The two magnets use the same chains. They differ in the distribution of balanced sign words in small rectangles. Permutations within columns let us change that distribution without changing any energy counts. We choose the distributions to match all the required marginals at once.

\Needspace{4.5\baselineskip}\subsection{The chains and their magnetic output}

Fix a positive integer \(B\). Place independent four-state clocks \(c\in\mathbb Z/4\) on vertical columns, charging \(B\) for each upward step that fails to advance by one. Independently add one marker chain in each column and one in each row, each with \(K\) states, charging \(B\) for a change. State zero marks an interval endpoint. Give every site a private independent uniform index in \(\{1,\ldots,J\}\), with \(J\) specified below.

In the initial model the preferred sign is \(p=(-1)^{c+1}\). The neutral sign \(w\) and magnetic sign \(S\) at that site have energy
\[
              B\big(\mathbf{1}_{w\ne p}+\mathbf{1}_{S\ne w}\big)-hS.
\]
Set \(u=e^{-\beta B}\) and \(z=e^{\beta h}\). Summing over both signs gives the factor \(U_p\) and the clock transfer matrix \(A\),
\[
 U_p=(1+u^2)z^p+2u z^{-p},\qquad
 A_{cc'}=U_{(-1)^{c+1}}u^{\mathbf{1}_{c'\ne c+1}}.                            \tag{3}\label{eq:3}
\]
The chains have positive transfer matrices. The influence of fixed ends on a central interval vanishes exponentially in its distance to the ends, uniformly in the end states, by Perron--Frobenius theory. Conditioning on the exterior of growing squares gives uniqueness, and the same estimates give exponential clustering. The pressure (log partition function per site) is \(\log\rho(A)+2\log(1+(K-1)u)+\log J\), analytic by simplicity of the Perron root \(\rho(A)\).

For \(|h|\le B/4\) the clock tends to a uniform cyclic phase. The positive right eigenvector is constant on each parity by symmetry. In the resulting two-state matrix the diagonal entries are \(2uU_\pm=o(1)\), and the off-diagonal entries have product \((1+u)^2U_+U_-\to1\). Hence \(\rho(A)\to1\). Dividing the diagonal entries by \(\rho(A)\) gives the probabilities of staying in the same parity. The opposite-parity destinations have weights in ratio \(1:u\) favoring the correct step. Stationarity then forces a uniform limiting phase. Also \(w=S=p\) with probability tending to one by \hyperref[eq:3]{(3)}. The marker chains freeze to independent uniform constants on their respective lines, yielding independent Bernoulli marks of density \(1/K\) in the transverse coordinate.

\Needspace{4.5\baselineskip}\subsection{Disjoint rectangles}

Fix integers \(0<T<M\). Consider a rectangle of width \(T<r\le M\) and height \(T<d\le M\). In each row require consecutive marks of the column chains at its left edge and just beyond its right edge. In each column require consecutive marks of the row chains at the bottom and just above the top. Two such rectangles sharing a site coincide, since its row determines the horizontal interval and its column the vertical one. Drop the top row when \(d\) is odd. Use the resulting rectangle of even height \(\ell=2\lfloor d/2\rfloor\ge T\) only if the original preferences alternate vertically in every retained column.

For each model define \(p'\) from the clocks, markers and indices. On a used rectangle the lower-left index selects an array of \(r\) balanced sign words of length \(\ell\), one per column. The reference draws the words uniformly and independently. The compressed model uses a rational distribution on the same arrays. A common denominator \(J\) suffices for both distributions and all the finitely many shapes. Set \(p'\) equal to the selected array there and to \(p\) elsewhere. Keep the chain costs and use the local sign energy
\[
           B\big(\mathbf{1}_{w\ne p'}+\mathbf{1}_{S\ne w}\big)-hS .
\]
All background terms are nonnegative integers. The rule has bounded range because every candidate rectangle and its terminating marks lie within a fixed distance of each site it contains.

Within each used column segment, match the old plus positions in order to the new plus positions and likewise for minus. Permute the pairs \((w,S)\) by this matching. Clocks, markers and indices stay fixed. Each map \(\Phi\) from the initial model has a bounded-range inverse, and \(\Phi_{\rm comp}\Phi_{\rm ref}^{-1}\) carries the reference to the compressed model. The matching pairs the two sign penalties exactly and preserves each column sum, hence the field energy. On a rectangular torus use the periodic lift. The next mark bounds each side by the corresponding period, even if the interval fills a whole period. The disjoint permutations therefore descend to the torus and give the joint count identity.

For the infinite-volume Gibbs equations consider two configurations \(x,y\) differing on a finite set. In either direction only rectangles in a fixed enlargement can change. Summing over all affected pieces and the touched chain bonds gives the finite energy differences
\[
            \Delta E'(\Phi y,\Phi x)=\Delta E(y,x).
\]
Indeed the permutations pair the local terms in each configuration separately. To transport a finite replacement in the target law, pull it back by \(\Phi\). Partition according to the finitely many old and new local patterns in an enlargement large enough to determine both permutations. On each part the pullback is a fixed pattern replacement, with unchanged exterior. The Gibbs ratio there is \(\exp(-\beta\Delta E)\), equal to the required target ratio. Summing the parts and applying the same argument to the inverse proves equivalence of the Gibbs equations, including for nonstationary laws.

Uniqueness and exponential clustering thus persist. The torus identity preserves pressure. Either full configuration on a square determines the other on its interior up to a strip of fixed width, so full entropy densities agree.

\Needspace{4.5\baselineskip}\subsection{Matching all observed marginals}

Set \(n=r\ell\). Call the intersection of a permitted observation set with a used rectangle a trace. Conditional on the clocks and markers, the arrays on distinct rectangles are independent. Conditional on the arrays as well, both models emit signs independently through the same channel from \(p'\), by \hyperref[eq:3]{(3)}. Thus we need only match the joint preference law on every trace for each shape.

For \(m\) rational-valued tests on arrays, the reference expectation vector is a rational convex combination of the vectors of test values. While the support exceeds \(m+1\), a rational affine dependence allows us to vary the coefficients until one first reaches zero. This leaves the expectations unchanged. The resulting entropy is at most \(\log_2(m+1)\).

\par\addvspace{4pt}\noindent\textbf{Regions.} One graph has at most \(G=(\ell+1)^r+(r+1)^\ell\) traces. For all the regional choices together with the extra graphs, the number of traces is at most
\[
       \left(k^2 2^{(r/k+2)(\ell/k+2)}+2^r+2^\ell\right)G^L.
\]
The terms count grid offsets and cell choices, column choices (including periodic ones), and row choices. Each trace has size at most \(\alpha n+(s+b+L)(r+\ell)\). Indeed, for a mask of scale \(t\le s\) tile by complete \(t\)-squares and count the fringe freely. For periodic columns count complete periods instead. Put \(b=1\) when no periodic observations are requested. Use one indicator for each binary outcome on each trace. Taking logarithms gives a compressed entropy per site at most
\[
                       \alpha+k^{-2}+o_{T\to\infty}(1).
\]
The error is uniform in aspect ratio since \(\log_2 G/n\le 1/n+\log_2(\ell+1)/\ell+\log_2(r+1)/r\).

\par\addvspace{4pt}\noindent\textbf{Individual sites.} Use one sign product per distinct subset of a trace. Their expectations determine the marginals by expanding cylinder indicators. Many traces can require the same moment, which this list counts only once. In each complete \(s\)-square a subset of the mask has at most \(D_s\) choices. Count the fringe freely and specify the graphs and their selected sites separately. This bounds the number of products by
\[
                      D_s^{n/s^2}\,2^{(s+L)(r+\ell)}G^L.
\]
Thus \(s^{-2}\log_2D_s+o_{T\to\infty}(1)\) bits per site suffice.

\Needspace{4.5\baselineskip}\subsection{Passing to the entropy density}

In the cold law the interval containing the origin has length \(j\) with probability \(jK^{-2}(1-1/K)^{j-1}\) in each direction, by counting the \(j\) possible offsets between consecutive marks. The probability either side is at most \(T\) is \(O(T^2/K^2)\). Clipping loses at most \(1/K\) of the sites, and the probability a side exceeds \(M\) tends to zero for fixed \(K\).

Fix \(L,\alpha,\epsilon\) first. For regions choose \(k\) so \(k^{-2}\) is sufficiently small, then fix the scale bound \(s\) and any period \(b\). For individual sites fix just \(s\). In both constructions choose \(T\) large for the shape estimates, then \(K\) large and finally \(M\) large for coverage. Used rectangles then cover arbitrarily close to unit density in the cold law.

For either model write \(\mu_\beta\) for the law at fixed \(h\) in the control interval. Its local limit \(\mu_\infty\) follows from the chain limits and bounded range. Let \(c_\beta\) be the entropy rate of the preferred signs \(p^\prime\) conditional on all clocks and markers, leaving the private indices random. Conditional on this environment the pieces are independent, with unused sites counted as singletons. Thus \(c_\beta\) is the expected conditional entropy of a whole piece rooted at the origin, counted as zero if no piece starts there. Indeed counting roots in an \(N\)-square differs from counting the observed pieces by at most \(O_M(N)\) bits at the boundary. The rooted expectation is local, with a continuous finite-alphabet entropy, so \(c_\beta\to c_\infty\). In the limit, specifying all frozen markers and cyclic phases on the enlarged square costs only \(O_{K,M}(N)\) bits.

Let \(e_+,e_-\) denote the probabilities of a sign error given either preference. Every column of the emission kernel sums to at most \(C=1+e_++e_-\), so the product kernel on \(n\) sites has column sums at most \(C^n\). For an output word of probability \(r>0\), apply the entropy tangent inequality of Section~2.5 to each input mass at the point \(r/C^n\). Weight by the corresponding transition probabilities and sum. The resulting bound for this column in nats is \(-r\log r+nr\log C\), with zero contribution if \(r=0\). Emission therefore loses at most \(\log_2 C\) bits per site. Conditioning gives \(h_{\rm mag}(\mu_\beta)\ge c_\beta-\log_2 C\), and \(C\to1\). Consequently
\[
 c_\infty\ \le\ \liminf_{\beta\to\infty}h_{\rm mag}(\mu_\beta)
 \ \le\ \limsup_{\beta\to\infty}h_{\rm mag}(\mu_\beta)
 \ \le\ h_{\rm mag}(\mu_\infty)=c_\infty .
\]
The first inequality uses conditioning and the last uses upper semicontinuity.

At zero temperature the output equals \(p'\). Each used site contributes on average \(\ell^{-1}\log_2\binom{\ell}{\ell/2}\to1\) bits in the reference, uniformly for \(\ell\ge T\) as \(T\to\infty\). The two support estimates bound the corresponding contributions in the compressed model. Unused sites contribute zero conditional entropy. Choosing the errors above with sum less than \(\epsilon\) proves \hyperref[thm:1]{Theorem~1} and the constructions in \hyperref[thm:2]{Theorem~2}.

\Needspace{4.5\baselineskip}\subsection{A converse from a common moment matrix}

Gavinsky and Pudl\'ak \cite[Theorem~3.6]{Gavinsky} use low-degree parities to bound the min-entropy of unbiased \(d\)-wise independent bits. Here two arbitrary laws share a matrix of parity moments.

\par\addvspace{5pt}\noindent\textbf{Lemma (pairwise unions).}\enspace
\emph{Let \(\mathcal F\) be a family of \(D\ge1\) distinct subsets of \(N\) sites. If binary laws \(p,q\) have the same marginal on \(A\cup B\) for every \(A,B\in\mathcal F\), then}
\[
                    |H(p)-H(q)|\le N-\log_2 D .
\]

\noindent\emph{Proof.} Set \(M=2^N\), \(C=M/D\) and \(v_x=(\prod_{i\in A}x_i)_{A\in\mathcal F}\), padded by zeros to dimension \(M\). The second moments of \(v_x\) agree by the union hypothesis. Number the words by decreasing \(q_x\). Choose an orthonormal basis \(e_i\) with \(v_x\) in the span of the first \(x\) basis vectors in this order, by successive orthogonalization. Put \(K_{xi}=|\langle e_i,v_x\rangle|^2\). Then
\[
 \sum_i K_{xi}=D,\quad \sum_x K_{xi}\le M,\quad
 \sum_x K_{xi}p_x=\sum_x K_{xi}q_x=:m_i .
\]
The column bound follows from orthogonality of the distinct parity functions. Also \(K_{xi}>0\) implies \(q_x\le q_i\).

Temporarily use nats and write \(f(y)=-y\log y\). If \(r=q_i>0\), use the tangent bound \(f(p_x)\le r/C-p_x-p_x\log(r/C)\) and \(f(q_x)\ge-q_x\log r\) on the column support. The terms in \(\log r\) cancel, giving
\[
 \sum_x K_{xi}\big(f(p_x)-f(q_x)\big)
 \le Dq_i+m_i(\log C-1).
\]
For \(q_i=0\) both sides vanish. Sum over \(i\), use \(\sum_i m_i=D\), interchange \(p,q\) for the reverse inequality and convert to bits. \(\square\)

For \(\alpha=0\) the converse is immediate. Otherwise fix a large tile side \(u\) and set \(j=\lfloor u^2\alpha/2-1\rfloor>0\). In a large square take all sets choosing exactly \(j\) sites in each complete \(u\)-tile and none in the fringe or outside. Every \(s\)-square meets at most \((\lfloor s/u\rfloor+2)^2\) tiles. Thus every pairwise union is allowed for all sufficiently large \(s\), since \(2j/u^2<\alpha\). Letting the large square grow, the lemma bounds the gap by
\[
  1-u^{-2}\log_2\binom{u^2}{j}
  \le 1-H_2(j/u^2)+u^{-2}\log_2(u^2+1).
\]
For the inequality use that \(j\) is a mode of the binomial law with parameters \(u^2,j/u^2\), so its mass is at least \(1/(u^2+1)\). Taking \(u\) arbitrarily large proves \hyperref[eq:2]{(2)} uniformly over the laws.

\Needspace{6\baselineskip}\section{A binary magnet at zero field}\label{sec:3}\markright{A binary magnet at zero field}

\namedthm{3}{Line threshold}\label{thm:3}\begin{claimbody}Fix \(L\ge1\) and an integer \(B>0\). There is a translation-invariant finite-range interaction on \(\{-1,1\}^{\mathbb Z^2}\) with a unique, exponentially clustering Gibbs law at zero field and every positive temperature. On any union of \(L\) affine lines the spins are independent fair signs. A specified finite product of spins in columns \(0,\ldots,L\) has mean \(\tanh(\beta B/2)\). The entropy per site is
\[
                       H_2\big((1+e^{\beta B})^{-1}\big).
\]
The law converges on cooling to a zero-entropy law, giving a one-bit difference from independent fair signs. This example uses many-spin interactions and requires no equality of pressures.\end{claimbody}

Baake and Grimm \cite[Section~5]{r1} discuss how Ledrappier's planar system shares its diffraction with independent fair signs. Here agreement extends to the entire joint law on any \(L\) lines at each positive temperature.

\Needspace{4.5\baselineskip}\subsection{The interaction and its moments}

For Laurent polynomials over \(\mathbb F_2\) in two variables, write \(z^a\) for the monomial at \(a\in\mathbb Z^2\), \(|f|\) for support size and \(\chi_f\) for the spin product on that support. Set
\[
 d_0=(0,1),\qquad d_j=(1,j)\quad(1\le j\le L),\qquad
 P=\prod_{j=0}^L(1+z^{d_j}).
\]
Charge \(B\) at \(x\) if \(D_x=\chi_{z^xP}=-1\) and zero otherwise. For \(L=1\) the two directions form an integral basis, in which this is the square plaquette model. Set \(K=\beta B/2\) and \(\lambda=\tanh K\). We will prove
\[
 \mathbb E\chi_Q=
 \begin{cases}
  0 & P\nmid Q,\\
  \lambda^{|f|} & Q=Pf .
 \end{cases}                                                          \tag{4}\label{eq:4}
\]
For the square and triangular plaquette models, Chleboun and coauthors \cite[Eq.~(5.2)]{r2} give the corresponding multispin formula and credit Holszty\'nski and S\l awny \cite[Section~4.4]{HS}. We first construct the law in \hyperref[eq:4]{(4)} and then prove that arbitrary boundary conditions select it.

Put \(H=1+\sum_{j=1}^L j\). The coordinate spans of \(P\) are \(L,H\). For a nonzero product the extreme degrees in either coordinate add, since the leading and trailing coefficients multiply in a Laurent domain. Thus if \(Pf\) is supported in a square \(I\), every plaquette indexed by \(\operatorname{supp}f\) lies wholly inside \(I\). Write \(E_I=\{x:x+\operatorname{supp}P\subseteq I\}\) for the internal origins. Relative to independent fair spins on \(I\), take the density
\[
                   \prod_{x\in E_I}(1+\lambda D_x).
\]
Expansion gives \hyperref[eq:4]{(4)} for every character in \(I\). Indeed a subset of origins contributes exactly when its polynomial \(f\) satisfies \(Pf=Q\), and cancellation makes the choice unique. In particular the density integrates to one. The characters determine the law, so these square laws are consistent and stationary. The plaquette signs are independent with mean \(\lambda\), and the conditional law on each fiber is uniform. For a replacement far enough inside a square, every touched factor is included. Since \(1+\lambda D_x=e^{KD_x}/\cosh K\), the ratios give the Gibbs equations. Denote this law by \(\mu\).

To see the line obstruction, maximize over a nonempty support of \(Pf\) the dot product with each of
\[
                   \pm(-2i-1,2),\qquad 0\le i\le L,
\]
breaking ties by larger first coordinate. The maximizer is unique under this order and equals the sum of the maximizing points of the factors. The leading term cannot cancel. The signs of the dot products with \(d_0,\ldots,d_L\) distinguish all \(2(L+1)\) directions. If two maxima coincided, the decomposition maximizing the first order would also maximize the second, forcing the same endpoint of every segment \(\{0,d_j\}\). Thus the selected points are distinct. On any line the tie-broken maximum is an endpoint, so a line contains at most two selected points. No \(L\) lines can contain them all. Hence every nonempty product on \(L\) lines has mean zero by \hyperref[eq:4]{(4)}, giving independent fair signs by expansion of cylinder indicators. The support of \(P\) itself lies in columns \(0,\ldots,L\) and its product has mean \(\lambda\).

\Needspace{4.5\baselineskip}\subsection{Uniform control of the boundary}

Let \(I\) be a square of side \(N\) and enlarge it by \(w\) sites on each side. For arbitrary fixed exterior spins let \(\nu\) be the Gibbs measure in the enlarged square. We will show
\[
                 \|\nu_I-\mu_I\|_{\rm TV}\le C|I|e^{-cw} .
                 \tag{5}\label{eq:5}
\]
All constants depend only on \(L,\beta,B\). We compare expectations of tests \(F\) on \(I\) with \(|F|\le1\), using flips whose affected plaquettes lie wholly inside the enlarged square. Thus the same calculation applies to \(\nu\) and to \(\mu\).

\par\addvspace{4pt}\noindent\textbf{Cancellation by flips.}
Write \(\tau_g\) for the flip on the support of \(g\). It changes the plaquettes on the support of \(g\bar P\), where \(\bar P(z)=P(z^{-1})\). Set
\[
 C_L=2(L+1)(H+1)+2^{L+1},\qquad \rho=1-e^{-\beta B C_L}<1 .
\]
Suppose \(m\) flips have pairwise disjoint sets of affected energy terms, each of size at most \(C_L\), in the weight being used. Spin supports may overlap. For any flip let \(t\) be the change of log weight. Pairing configurations related by this flip leaves the weighted sum of an odd test \(Z\) unchanged when \(Z\) is replaced by
\[
                          Z\,\frac{1-e^t}{1+e^t}.
\]
The multiplier is bounded in absolute value by \(\rho\), since \(|t|\le\beta B C_L\). It is invariant under the remaining flips by disjointness. Thus if \(Z\) is odd under all \(m\) flips and \(|Z|\le1\), its weighted sum has absolute value at most \(\rho^m\) times the total mass.

Use \(m\ge1\) with
\[
         \big((L+1)(H+1)+(H+2)H+H\big)(m+1)\le w .
\]
The last \(H\) in the coefficient allows an extra plaquette span around the flipped sites.

\par\addvspace{4pt}\noindent\textbf{Averaging along lines.}
For a nonempty intersection of \(I\) with a lattice line in direction \(d=d_j\), write its endpoints as \(a,b=a+kd\). All directions are primitive. Extend the flip by \(n=(H+1)(i+1)\) sites at each end for \(0\le i<m\). Then
\[
 g_n=\sum_{l=-n}^{k+n} z^{a+ld},\qquad
 g_n\bar P=(z^{b+nd}+z^{a-(n+1)d})\prod_{l\ne j}(1+z^{-d_l}).
\]
The extensions use margin at most \((L+1)n\). Each affected set lies in the two rectangles obtained by adding \([-L,0]\times[-H,0]\) to the displayed endpoints. For distinct \(n\) these rectangles are disjoint along the coordinate where \(d\) has component one. All the flips restrict to the same line flip \(\tau\) on \(I\). Replacing \(F\) by \((F+F\circ\tau)/2\) therefore costs at most \(2\rho^m\) in either expectation, by applying cancellation to the half-difference. Do this for all at most \((L+1)|I|\) distinct intersections. The averages commute, preserve the bound one and leave the final test invariant under every line flip.

This averaged test depends only on the internal plaquettes. Indeed in its character expansion every surviving support has even intersection with every line in each direction. Along a line this means its monomials can be paired, so it is divisible by \(1+z^{d_j}\). Divide out the factors in decreasing order of \(j\). For \(i<j\), translation by \(d_j\) shifts the parallel \(d_i\)-lines by a nonzero offset. Evenness before division says that the quotient's line parities are invariant under this shift. They have finite support and hence are all zero. Thus divisibility holds by the entire product \(P\). The coordinate bounds above make the quotient internal.

\par\addvspace{4pt}\noindent\textbf{Removing internal plaquettes.}
Let the current test \(F\) depend on the remaining internal plaquettes and take an origin \(x\) of least second coordinate among them. For \(n=(H+1)(m+1)+i\), \(0\le i<m\), use
\[
 g_n=z^x\prod_{j=0}^L\left(\sum_{l=0}^{n-1}z^{-ld_j}\right),
 \qquad g_n\bar P=z^x\prod_{j=0}^L(1+z^{-nd_j}).
\]
The spin margin is at most \(nH\). Each flip changes \(D_x\) and at most \(2^{L+1}-1\) other plaquettes, all strictly lower. After deleting \(D_x\) the affected sets are disjoint. In fact every other height is \(x_2-nt\) with \(1\le t\le H\). The ranges of \(nt\) for successive \(t\) are disjoint since \((H+2)t<(H+1)(t+1)\) for \(t\le H\).

The value \(F'=F\circ\tau_{g_n}\) is independent of the choice of \(n\). Replace \(F\) by
\[
                 \tfrac12\big((1+\lambda D_x)F+(1-\lambda D_x)F'\big).
\]
This averages over \(D_x\) with mean \(\lambda\), removing its dependence and preserving the bound one. The cost is the weighted sum of \((F-F')/2\) under the old weights multiplied by \(1-\lambda D_x\). This removes the common energy term, since \(e^{KD_x}(1-\lambda D_x)\) is constant. The new mass is at most two and the half-difference is odd under every flip. Hence the cost is at most \(2\rho^m\) in either expectation.

At most \(|I|\) removals leave a constant. Telescoping in both laws gives a difference at most \(4(L+2)|I|\rho^m\). Taking \(m\) proportional to \(w\) for large \(w\) and increasing \(C\) for bounded \(w\) proves \hyperref[eq:5]{(5)}. Mixing over exterior spins and letting \(w\) grow proves uniqueness.

\Needspace{4.5\baselineskip}\subsection{Entropy and scope}

Suppose local tests of absolute value at most one have supports \(A,A'\) separated along a coordinate by a gap of at least \(mH\), \(m\ge1\). Their covariance is bounded by
\[
                         2^{|A|+|A'|}\lambda^m .
\]
For characters divisible by \(P\) on both sides, the quotients have disjoint supports by the coordinate bounds, giving independence. Otherwise the product of the means vanishes. A nonzero joint mean requires the sum of the two character polynomials to equal \(Pf\). If the first support ends at coordinate \(a\), consider the \(m\) cuts \(d=a+iH\), \(0\le i<m\). For \(|f|<m\), at least one slab \((d-H,d]\) contains no origin of \(f\) since the slabs are disjoint. At this cut every translated plaquette lies wholly on one side, so splitting \(f\) gives a quotient on each side, a contradiction. Thus \(|f|\ge m\) and \hyperref[eq:4]{(4)} bounds the character covariance by \(\lambda^m\). Expanding the tests, whose character coefficients have modulus at most one, proves the estimate.

For \(N\ge H\) a square of side \(N\) contains \((N-L)(N-H)\) internal plaquettes. Their signs have negative probability \((1+e^{\beta B})^{-1}\). Their defining rows are independent over \(\mathbb F_2\) by cancellation, so the uniform fiber contributes precisely \(N^2-(N-L)(N-H)\) bits. This proves the entropy formula. As \(\lambda\to1\), the square densities converge to the uniform law on the all-positive plaquette fiber. Its entropy per site tends to zero.

\par\addvspace{4pt}\noindent\textbf{Scope.}
Consider stationary binary Gibbs laws for translation-invariant finite-range interactions. With only pair and one-site terms, agreement on all lines fixes the mean energy of either interaction under both laws. Applying the variational principle in both directions at the same temperature gives equal entropy densities.

Even for many-spin interactions, suppose two families of such laws have the same magnetization at every real field and every positive temperature. Their entropy densities agree at each \((\beta,h)\) where both stationary Gibbs laws are unique. To see this, write \(U,V\) for the background energies per translate and \(s\) for entropy density in nats. The dimensionless pressure \(p_U(\beta,h)\) is the maximum of \(s+\beta(hm-\mathbb E U)\) over stationary laws, attained at the Gibbs law. Fix \(\beta>0\). For \(\Delta(h)=p_U(\beta,h)-p_V(\beta,h)\) and common magnetization \(m(h)\), using the maximizing laws at \(y\) for \(U\) and at \(x\) for \(V\) gives
\[
         \Delta(y)-\Delta(x)\le \beta(y-x)(m(y)-m(x)).
\]
Subdivide into \(n\) equal steps and telescope. This divides the right side by \(n\). Let \(n\to\infty\) and exchange \(x,y\) to obtain constancy.

Write \(U(+)\) for the all-plus value. A reversed spin saves at most a fixed \(C\) in background energy. Bounding entropy by single-site entropy and optimizing over the reversed fraction gives
\[
 0\le p_U(\beta,h)-\beta(h-U(+))\le \log(1+e^{\beta(C-2h)}).
\]
Taking \(h\to+\infty\) shows that \(p_U+\beta U(+)=p_V+\beta V(+)\). At fixed \(h\) denote the common quantity by \(p^*(\beta)\) and put \(a_U(\beta)=h m-\mathbb E U+U(+)\) in the chosen Gibbs law. For \(t>\beta\) the variational inequalities give
\[
        a_U(\beta)\le\frac{p^*(t)-p^*(\beta)}{t-\beta}\le a_V(t).
\]
Along \(t\downarrow\beta\), compactness gives a subsequential local limit for the second family. It satisfies the Gibbs equations by continuity of the finite-patch ratios. Uniqueness at \((\beta,h)\) therefore gives \(a_U(\beta)\le a_V(\beta)\). Interchanging the families gives equality, hence equal entropies by \(s=p^*(\beta)-\beta a_U(\beta)\) and its counterpart for \(V\).

\Needspace{12\baselineskip}\section{What a rational field can encode}\label{sec:4}\markright{What a rational field can encode}

Theorems 1--3 are independent of this section. We now make the choice of sign law depend on the field, keeping all background energies fixed. The controller uses only the clock transitions in \hyperref[eq:3]{(3)}. Its own variables are neutral.

Planar finite-range interactions with no zero-temperature limit were constructed by Chazottes and Shinoda \cite{CS} and by Barbieri, Bissacot, Dalle Vedove and Thieullen \cite{r3}. Gayral, Sablik and Taati \cite[\S7.4, Theorem~62 of the preprint]{r4} prove \(\Sigma^0_3\)-completeness of chaoticity with a computable potential as input. They also realize closed, connected \(\Pi^0_2\)-computable sets of probability measures on the binary sequence space as ground-state sets up to computable affine homeomorphism. Here each problem uses a fixed interaction with a unique Gibbs law at every positive temperature. Its input is a rational uniform field, and the question concerns a specified observation. For the memory problem the observed cold limit exists even on negative inputs.

\par\addvspace{4pt}\noindent\textbf{Decision problems.}
Fix a positive integer \(B\), set \(I=[-B/4,B/4]\), and write
\[
 \theta=\tfrac12+2h/B,\qquad
 \theta_e=3\cdot 2^{-e-2},\qquad h_e=\tfrac B2(\theta_e-\tfrac12)\quad(e\ge0).
\]
An input is a rational number in \(I\), with the extra promise \(h=h_e\) in (i). For precision, a pair of natural numbers \((l,r)\) codes \(\theta=\min(1,l/(r+1))\) and hence \(h\). Every rational field in \(I\) has such a code. We use computable many-one reductions. A \(\Sigma^0_3\) predicate has the form \(\exists i\,\forall r\,\exists t\,R(e,i,r,t)\) for decidable \(R\). The complements form \(\Pi^0_3\).

\begin{enumerate}\tightlist
\item \textbf{Entropy endpoints.} The sign law and its entropy density converge throughout \(I\). At \(h_e\) the limiting density takes one of two fixed values. In \(e\), attaining the higher value is complete for the recursively enumerable sets. The index is computable from the promised field by locating the dyadic band of \(\theta\).
\item \textbf{Convergence.} For a second model, convergence of the sign entropy density is \(\Pi^0_3\)-complete, as is convergence of the sign law on finite windows. For a separate block model, convergence of a specified four-spin expectation is \(\Pi^0_3\)-complete.
\item \textbf{Memory.} In a further block model the sign law converges throughout \(I\). For every fixed strip height at least two, existence of a finite classical realization of the limiting strip is \(\Sigma^0_3\)-complete. So is existence of a finite quantum realization. A single row always has a finite classical realization.
\end{enumerate}

In (i) and the entropy construction of (ii) a reference model matches all the protected observations of \hyperref[thm:1]{Theorem~1}. In the block models every single line has the same law as in its reference at every positive temperature and field. We first establish the common physical construction, then give the programs and reductions.

\Needspace{4.5\baselineskip}\subsection{The neutral controller}\label{sec:ctl}

Retain \(u,z,A\) from \hyperref[eq:3]{(3)}. A program specifies stationary laws \(\nu_j(\theta)\) on horizontal sign sequences. We use three such programs below. At each stage the word probabilities at rational arguments are rational. The three programs admit primitive recursive calculations of these probabilities and of the meshes used below. On each fixed window the total variation distance between consecutive stages tends to zero uniformly in \(\theta\).

\par\addvspace{4pt}\noindent\textbf{Controller lemma.}\enspace
For each of these programs one can add a finite neutral alphabet with integer background energies. At every positive temperature and finite field the resulting model has a unique exponentially clustering Gibbs law and analytic pressure. At a fixed field in \(I\), the joint accumulation laws of the command \(Y\) and the clocks are obtained by repeating a subsequential limit of \(\nu_j(\theta)\) vertically and adjoining independent uniform cycling phases in the columns. Every such limit occurs. If the stages converge uniformly in \(\theta\) on every fixed window to stationary row laws, the joint convergence on cooling is uniform on each fixed window.

Marsan and Sablik \cite[Theorem~5.1 and Section~6]{Marsan} realize zero-noise limits for cellular automata and use a noise bias as an input. Here the program infers the field from two rare events in the magnetic clock. We first prove that the underlying dynamics selects a unique Gibbs law, independently of what the program computes.

\par\addvspace{4pt}\noindent\textbf{One row of the interaction.}\enspace
Set \(X=u^4\). A site stores a clock \(c\), a bit \(d\) marking a left endpoint, a tape symbol \(\sigma\) on \(q\) letters, and a command \(Y=\pm1\), together with the private choices specified below. On a horizontal cycle start with the four registers at each site. For the clock take the transition
\[
 K(c,c')=A_{cc'}\,r_{c'}/(\lambda r_c),\qquad Ar=\lambda r,\quad r>0.
\]
Conditional on this clock step, make the following draws independently across sites. A copy on \(v\) letters gives weight one to agreement and \(t=X^{100}\) to each other letter, with sum \(Z_v=1+(v-1)t\).

\begin{enumerate}
\tightlist
\item Read each neighbor through its own copy of the \emph{pair} \((d,\sigma)\) on \(2q\) letters. Draw independent reset and write bits with odds \(X^{10}\) and \(X\). The tape rule below uses the two reads, the site's own old pair, the clock edge and the reset bit. Copy its proposal to \(\sigma'\). If the write bit is set and the old tape displays a sign, copy that sign to \(Y'\). Otherwise copy \(Y\) to \(Y'\).
\item Independently update the delimiter. For fixed integers \(C\ge1,\ m\ge2\) chosen below, set \(H=1+CX\), \(J=t(1+CX^m)\) and take
\[
 a=\Pr(0\to1)=\frac{X^{101}}{1+X^{101}},\quad
 g=\Pr(1\to0)=\frac{J}{H+J}.
\]
After multiplication by \(Z_d^*=(1+X^{101})(H+J)\), the two rows of the transition matrix are \((H+J,X^{101}(H+J))\) and \((1+X^{101})(J,H)\). Each entry is a sum of \(2(C+1)\) monomials counted with multiplicity. Within the chosen entry draw a private index with probabilities proportional to these monomials.
\end{enumerate}

Store both reads, both bits and the index at the lower site. Each factor \(X^b\) costs \(4Bb\) in energy. Charge the two read errors on horizontal bonds and all remaining controller terms on the vertical bond. Let \(b_i\) be the sum of exponents for the choices and outputs at \(i\). For a cycle of width \(w\) the joint transition, including private choices, is
\[
 \prod_{i=1}^w K(c_i,c'_i)\frac{X^{b_i}}{\mathcal Z},\qquad
 \mathcal Z=Z_{2q}^2(1+X^{10})(1+X)Z_qZ_2 Z_d^* .
 \tag{6}\label{eq:ctlrow}
\]
Indeed, summing over the new tape and command gives \(Z_q Z_2\) for every proposal. The delimiter and index sum gives \(Z_d^*\), and summing the reads and bits gives the remaining factors. In particular the normalizer is independent of the old row and the clock edge.

Over \(n\) steps the clock factors telescope to
\[
 \lambda^{-wn}\prod_{i=1}^w\frac{r_{c_{i,n}}}{r_{c_{i,0}}}
 \prod_{i=1}^w\prod_{s=0}^{n-1} A_{c_{i,s},c_{i,s+1}}.
\]
Draw the emission pairs conditionally as in Section~2.1. Their denominators cancel the \(U_p\) in \(A\). Thus for an interior replacement the end factors cancel and the ratio includes exactly the changed Boltzmann factors, including every touched bond. This proves the Gibbs equations in any bulk limit. The subsequent column permutations transport the equations as in Section~2.2, since the controller never reads the emission pairs. For pressure one can sum the open slab from the top using \hyperref[eq:ctlrow]{(6)}. For fixed parameters the end factors and the cost of closing the vertical seam change the logarithm by \(O(w)\). Hence the pressure is \(\log\lambda+\log\mathcal Z\) plus the independent marker and index contributions when present, and is analytic.

\par\addvspace{4pt}\noindent\textbf{What a reset erases.}\enspace
A segment runs from a delimiter \(a_0\) to just before the next delimiter \(b_0\). The tape alphabet includes a blank and a front \(F\). Use the following priority order.
\begin{enumerate}
\tightlist
\item At a delimiter on reset, or at a nondelimiter reading \(F\) on the left, propose \(F\), overriding every other instruction.
\item Otherwise a site currently carrying \(F\) proposes a launch symbol at a delimiter and a blank elsewhere, independently of the tape ahead.
\item Otherwise apply the finite work rule. Use an end symbol on the left at a delimiter and on the right when the right read reports a delimiter. The all-blank neighborhood stays blank. Complete the rule arbitrarily on malformed work data.
\end{enumerate}
Assume fixed delimiters and faithful tape and neighbor copies. Couple arbitrary starting tapes using the same reset bits and clock edges. After \(l\) transitions from a reset at \(a_0\), the first \(\min(l,b_0-a_0)\) cells agree. Indeed for \(1\le l\le b_0-a_0\) the last of these cells carries \(F\). It forces the next cell, ignores uncleared data itself, and shields every earlier cell by locality. The right delimiter stops the front, after which both ends are insulated. A second reset starts another such front and preserves the agreement induction. This removes spurious heads, partial registers and old tape displays. The separate command register needs an additional argument.

\par\addvspace{4pt}\noindent\textbf{Erasure at every temperature.}\enspace
Use independent random maps at each step. A \(v\)-letter copy faithfully transmits its input except with probability \(vt/Z_v\), when it redraws uniformly. A delimiter refreshes with probability \(a+g\le1\) to a bit of mean \(p=a/(a+g)\), and otherwise persists. The formulas give \(X^{101}/2\le a+g\le 2X^{100}\) and \(X/6\le p\le (2+2C)X\).

For every \(X\) we seek a duration \(s\) for which, with probability at least \(1-1/[4(2s+1)]\), the final \((d,\sigma,Y)\) at a given site agrees across all starting rows for each common clock input. The test compares outputs for the same input in the finite backward cone.

For small \(X\) write \(s_i=1200\lceil X^{-i}\rceil\). After at least \(s_{102}\) steps, all delimiters within distance \(s_2\) have refreshed except with probability \(O(s_2 e^{-s_{102}X^{101}/2})\). Given these refreshments their values are independent with mean \(p\). The probability of missing a left endpoint at or to the left of the target or a strictly right endpoint within this distance is at most \(2e^{-p s_2}\). Both errors are smaller than every power of \(X\).

Take a further interval of length \(L'=s_{11}+2s_2\). At the selected left endpoint the chance of no reset in its first \(s_{11}\) steps is at most \((1+X^{10})^{-s_{11}}\), also smaller than every power. On the deterministic strip of width \(2s_2+1\) throughout the interval, the probability of any delimiter refresh, neighbor redraw or tape redraw is
\[
 O_q((2s_2+1)L' X^{100})=O_q(X^{87}).
\]
This last event depends only on fresh noise. Outside the exceptions the front has time to cross the segment. Even on the strip exception, failure requires an unresolved \((d,\sigma)\) among the \(2L'+1\) possible ancestors at the preceding cut. If their maximal failure probability was \(b\), independence of the strip exception from the past bounds the new probability by
\[
 o(X^{225})+O_q(X^{87})(2L'+1)b\ \le\ X^{225}+X^{75}b .
\]
Three intervals give at most \(4X^{225}\) at every subsequent cut by using the last three intervals. During a final \(s_{102}\) steps the command redraws except with probability at most \(e^{-t s_{102}}\). A union bound for tape failures during these steps gives total failure at most \(28801X^{123}\) for small \(X\), sufficient for \(s=2s_{102}+3L'\). This argument uses no assumption about correct computation.

For \(X\ge\delta>0\), with \(\delta\) fixed by the cold estimate, use three intervals of length \(l\). In the backward cone all relevant delimiters refresh in the first interval except with probability \(O(l(1-\delta^{101}/2)^l)\). If \(t\ge5/6\), a tape dependency has at most three parents and survives its own redraw with probability at most \(1/6\). A path of length \(l\) thus costs at most \(2^{-l}\) after summing paths. If \(t<5/6\), exclude all refreshes to zero in the cone, at cost \(O(l^2g)\). Then all delimiters after the first interval are one. The left neighbor is ignored. A faithful right read hides the right tape, and a redraw of the \emph{whole pair} is independent of that tape even when it reports zero. Only the central tape can matter. Its survival for \(l\) steps costs at most \((1-\delta^{100})^l\). Apply these path bounds at each cut of the final interval and allow the command to redraw there. First choose \(l\) large enough to make all exponential errors together less than half the required bound for \(s=3l\). Then choose \(C,m\) large, since \(g\le C^{-1}+X^{99+m}\) is uniformly small on \(X^{100}<5/6\).

\par\addvspace{4pt}\noindent\textbf{Local sampling and arbitrary Gibbs competitors.}\enspace
A failed test requests at most \(2s+1\) tests in the preceding slab. The slabs on a path have independent seeds. A union bound gives probability at most \(4^{-k}\) of reaching depth \(k\). For a reduced site use \(n\) steps of history. In the first \(\lfloor n/2\rfloor\) steps couple the clocks in the required columns. A random transition map drawn independently at each input has probability \(\alpha>0\) of sending all inputs to a specified state. In the last \(\lfloor n/(2s)\rfloor\) slabs test the controller backwards. The failure probability is at most
\[
  (2n+1)(1-\alpha)^{\lfloor n/2\rfloor}
       +4^{-\lfloor n/(2s)\rfloor}.
\]
Testing a site and its two neighbors recovers the private data with a bounded enlargement of the seed region. Thus a radius-\(n\) test returns the full site or a failure symbol with failure probability \(\delta_n\) exponentially small. Success fixes the answer for every completion. Regions more than \(2n\) apart give independent test records. These tests apply first on sufficiently wide cycles. Their joint laws with a fixed finite window pass to a bulk limit \(\mu\) by finite-dimensional compactness. Disjoint seed regions give exponential clustering. The independent marker chains admit the same clock coupling along their own axes, and local readouts preserve exponential clustering.

For the relation between row dynamics and equilibrium see Goldstein et al. \cite{PCA} and, for exponential ergodicity, Douglas and Mghirbi \cite{DG}. We prove uniqueness for the nearest-neighbor system before the local readout. Let \(\xi\) be any Gibbs competitor. Write \(\xi_r,\mu_r\) for their laws on the square of radius \(r\) and \(D_r=D(\xi_r\Vert\mu_r)\) in nats. Changing one boundary letter multiplies each interior probability by at most \(e^J\) for fixed \(J\), since only boundedly many bounded terms and their normalization change. Projection preserves this bound. Comparing mixtures of boundary kernels gives \(D_R=O(R+1)\).

Use \(n^{10}\) square boundaries at radii \(r+i(2n+1)\), \(1\le i\le n^{10}\), ending at \(R=r+n^{10}(2n+1)\). Let \(G_i\) be the conditional law inside boundary \(i\), projected to radius \(r\). The Gibbs equations give \(\xi_R G_i=\xi_r\) and \(\mu_R G_i=\mu_r\). Put \(L=\xi_r/\mu_r\) and \(S_i=\log G_i(L)\). Jensen's inequality gives
\[
       D_r\le\mathbb E_{\xi_R}S_i,\qquad
       \mathbb E_{\mu_R}e^{S_i}=1 .
\]
In the coupling of \(\mu_R\) with test records, let \(f_i\) be the minimum of \(S_i\) over outcomes with the given boundary record. If \(m_i\) sites fail then \(f_i\le S_i\le f_i+Jm_i\). Records on different boundaries are independent, so \(\mathbb E\exp(\sum_i f_i)\le1\).

Color sites by face and position modulo \(2n+1\), counting corners on each incident face. Within each color the tests are independent. If \(M_c\) counts failures of color \(c\), then
\[
 \mathbb E e^{M_c}\le \exp\!\big(n^{10}(2R+1)(e-1)\delta_n\big)\le e
\]
for \(R\le7n^{11}\) and large \(n\). Tilt the coupling by \(\xi_R/\mu_R\). Its entropy cost is \(D_R\), hence Jensen gives \(\mathbb E_{\rm tilt} F\le D_R+\log\mathbb E e^F\). Apply this once to \(\sum_i f_i\) and once to each \(M_c\). Summing gives
\[
 n^{10}D_r\le D_R+4J(2n+1)(D_R+1),
 \qquad n^7D_r\le D_R+1 .
 \tag{7}\label{eq:ctlshell}
\]
For fixed \(r\le n\), repeat with \(R\) as inner radius. The second outer radius is at most \(7n^{11}\), where the surface bound gives cost at most \(n^{12}\) for large \(n\). Two applications of \hyperref[eq:ctlshell]{(7)} give \(nD_r\le3\). Letting \(n\) grow proves uniqueness on every square. The independent decorations and the local change of variables preserve this conclusion as in Section~2.

\par\addvspace{4pt}\noindent\textbf{A scheduled clock scan.}\enspace
In a stationary row the delimiters are independent Bernoulli bits of mean \(p\), independent of the clocks. Search left including the origin and right starting one site beyond it. Write \(L_0,R_0\) for the numbers of initial zeros. Each has tail \((1-p)^l\) at length \(l\). Put \(N=L_0+R_0+1\), \(k=\lfloor\log_2 N\rfloor\), \(k_0=\lfloor\log_2(1/X)\rfloor\). For each fixed integer \(d\ge0\) and small \(X\), except with probability at most \((16+4C)2^{-d}\),
\[
 \lceil 2^{-d}/X\rceil\le L_0<\lceil 2^d/X\rceil,
 \qquad R_0<\lceil 2^d/X\rceil .
\]
Indeed the short left tail costs at most \(\lceil 2^{-d}/X\rceil p\) and each long tail at most \(6\cdot2^{-d}\) by \(p\ge X/6\). This uses only distinct columns up to the search cutoff on a sufficiently wide cycle. Thus \(2^{-d}/X\le N\le 2^{d+2}/X\) and \(|k-k_0|\le d+2\) on this event.

First consider a clean run with one reset at time zero. A launched head works on parallel binary tracks. It spends one step writing a symbol and a pending move, and the next transferring its control to the indicated cell, clipping outward moves to a stay. The launch is a pending stay at time two. By induction the head lies at an offset at most \(i\) on its \(i\)-th instruction at time \(3+2i\), starting with \(i=0\). The front has passed its neighbors within the segment, so it sees actual end tests and a blank initial tape. This also follows by comparing with a blank run using the prefix agreement above. On the first rightward sweep it records at offset \(i\) the clock edge from time \(3+2i\) to \(4+2i\). This schedule is fixed before any readings.

Evaluate this schedule even on paths where printing later fails. Conditional on the delimiter and reset schedule, the ideal readings are independent stationary edges in distinct columns. Set \(b=\beta B\). Let \(f_v\) be the probability of starting with preference \(v=\pm1\) and remaining in the identical clock state. If \(\pi\) is the stationary phase law and \(c\) is either phase with that preference, then \(f_v=2\pi(c)uU_v/\lambda\). From \hyperref[eq:3]{(3)}, for \(b\ge400\) and \(|h|\le B/4\), the two parity rows give \(|4\pi(c)-1|\le4u^{3/4}\), \(1\le\lambda\le1+10\sqrt u\). Consequently
\[
 \left|\frac{2f_v}{uz^v}-1\right|\le20\sqrt u,\qquad
 f_v\ge u^{5/4}/4 .
\]
For \(|k-k_0|\le d+2\) and large \(k_0\), \((16/5)b\le k\log 2\le8b\), so \(Nf_v\ge 2^{k/2}\). By Chebyshev the probability of either relative error exceeding \(\tau=2^{-k/8}\) is at most \(2\cdot2^{-k/4}\). On success set \(E=20\sqrt u+2\tau\le22\cdot2^{-k/16}\). Then \(0<2\widehat f_v<1\) and \(\ell_v=\log(2\widehat f_v)\) differs from \(-b+v\beta h\) by at most \(2E\), since \(|\log(1+w)|\le2|w|\) for \(|w|\le1/2\). In particular \(\ell_-+\ell_+\le-b\). Subtracting the ideal ratio in
\[
 y_*=\tfrac12+2\,\frac{\ell_- -\ell_+}{\ell_-+\ell_+}
\]
gives \(|y_*-\theta|\le2E\). Clipping to \([0,1]\) preserves the bound.

\par\addvspace{4pt}\noindent\textbf{Integer arithmetic and stage selection.}\enspace
Compute the grid tests below, overwriting the result by \(1/2\) if either count \(n_v=N\widehat f_v\) fails \(0<2n_v<N\). For valid counts these tests round the clipped estimate upward on the grid of denominator \(D=2^{\lfloor k/1600\rfloor}\). Start at \(1\) and scan \(i=D-1,\ldots,0\), retaining \(i/D\) whenever \(y_*\le i/D\). Multiplication by the negative log sum reverses this inequality, so the exact test is
\[
 (2n_+)^{3D+2i}N^{5D-2i}\ \le\ (2n_-)^{5D-2i}N^{3D+2i}.
 \tag{8}\label{eq:ctlcompare}
\]
On the successful event the resulting \(y\) has error at most \(44\cdot 2^{-k/16}+1/D\le45/D\le1/(k+1)\) eventually.

At stage \(j\) choose \(M_j\ge1\) so a change of argument by at most \(2/M_j\) changes each window law of length at most \(j\) by at most \(1/(j+1)\) in total variation. Search over pairs \((D'-1,w)\) with \(D'\ge1\). The bits of \(w\) must give, at each \(a/M_j\), \(0\le a<M_j\), a list of \(D'\) blocks of length \(j+1\) in the proportions prescribed by \(\nu_j(a/M_j)\). Test counts by integer cross multiplication. Joint denominator clearing guarantees termination. Concatenation gives period \(P_j=D'(j+1)\). On \(1\le r\le j\) sites a uniform offset differs in law from the target at this mesh point by at most \(2(r-1)/(j+1)\). Replacing the concatenation by a uniform choice of a periodically repeated block costs at most one seam probability \((r-1)/(j+1)\). Replacing this law by its stationary target costs at most the same amount, since every internal offset has the correct marginal.

A fixed counter program computes the tables in order. Pack \(M_j-1,P_j,w\) by nesting \([a,b]=2^a(2b+1)\) to the right. Simulate \(k\) instructions from zero, retaining the last completed code. Counter operations use zero, copy, increment, truncated decrement and tests. The program publishes a completed code in one step. Each counter and the output are at most \(k\) by induction. The latest stage \(j(k)\) therefore advances at most one per tick and tends to infinity since each search terminates. Use a default before the first result. Since \(2^v\ge v+1\), the code dominates \(M_j(P_j+1)\), which is thus at most \(k\) once published. Choose the word at \(a=\min(M_j-1,\lfloor M_jy\rfloor)\). Its argument differs from \(\theta\) by at most \(1/(k+1)+1/M_j\le2/M_j\) on a successful scan.

These computations use a fixed number of \(N\)-bit tracks. A carry, borrow, comparison or shift takes a bounded number of sweeps. Counting two hit tracks and an all-ones track by shifts and additions gives \(n_\pm,N\), and further shifts give \(k\). Each product in \hyperref[eq:ctlcompare]{(8)} uses \(O(D\log N)=o(N)\) bits. There are \(O(D)\) tests of \(O(D)\) factors, with at most \(2N\) additions per factor. The counter simulation costs \(O(k+1)\) register operations. Unpack by shifts, find the mesh index by integer division and fill the output periodically. Since the packed code, period and mesh denominator are at most \(k\) once a positive stage is reached, even restarting the digit search for every output bit takes at most \(O(N^2)\) register operations per bit. The complete program therefore fits \(K_0N^3\) register operations for a fixed integer \(K_0\) and large \(N\). A run of \(a\) operations freezes the correct output by \(8aN+N+2\) updates. Thus \(T=8K_0+3\) guarantees the display by \(TN^4\) and throughout the next \(N^2\) updates, with no later conflicting display before reset.

\par\addvspace{4pt}\noindent\textbf{From one run to a window law.}\enspace
Use \(U=\lceil X^{-11}\rceil\) steps followed by \(V=\lceil(T+2)X^{-8}\rceil\) steps. Take the segment covering the origin at the start. On the length event above, \(N\le U\) and \((T+1)N^4+1\le V\) for small \(X\). Use the last left reset in the first part. The probability of no such reset is at most \(2X\), and that of a reset in the second part is at most \(VX^{10}\). On the deterministic strip of radius \(U\) about the left endpoint exclude delimiter refreshes and neighbor or tape redraws. This costs at most
\[
           (2U+1)(U+V)(5q+2)X^{100}.
\]
The tape never reads the write bits. Choose the \(N^2\) write times for each site with these bits masked, then expose them independently. The cost of a missed site or a command redraw anywhere on the segment is at most
\[
 N(1+X)^{-N^2}+2N(U+V)X^{100}=O_d(X).
\]
These bounds and the scan estimate precede any conditioning on success.

For a specified joint clock and command pattern on an \(r\)-square, evaluate its probability given the bottom command word by repeating the word vertically and adjoining independent uniform cycling phases. Call this ideal test \(F\), taking values in \([0,1]\). The actual probability differs from the stationary mean of \(F\) by at most
\[
                   (8r^2+42r)u^{3/4}.
\]
Indeed clock missteps and command changes within the square cost at most \(8r^2u^{3/4}\). To separate the bottom phases and commands, keep the commands from \(\lceil u^{-2}\rceil\) steps earlier. A command changes with probability at most \(3X\) per step. Conditional on that earlier row, the future clocks use independent transitions, each entry of \(K\) being at least \(u^{5/4}/8\). Subtracting this multiple of the stationary law gives per-entry error at most \(e^{-\lceil u^{-2}\rceil u^{5/4}/8}\le8u^{3/4}\) after the lag. Adding the stationary phase error and summing over four states gives, with the command drift, at most \(42ru^{3/4}\).

Average \(F\) over \(J_0=(k_0+1)^2\) consecutive horizontal translates. Stationarity preserves its mean. The probability of a delimiter cutting the enlarged window is at most \((J_0+r)p\). On success the average differs from the periodic mean by at most \(P_j/J_0\), where \(j=j(k)\). Its further error relative to the ideal test under \(\nu_j(\theta)\) is at most \((2r-1)/(j+1)\), by the two seams and the mesh estimate. These finite-cycle bounds pass to the bulk by taking the cycle sufficiently wide for the given pattern and tolerance.

Given \(\eta>0\), first choose \(d\) and then \(k_0\) large so the total failure probability is at most \(\eta\), the phase and bulk approximation together cost at most \(\eta\), and the period and table errors each cost at most \(\eta\). Since \(|k-k_0|\le d+2\) on success, vanishing jumps bound the remaining change to \(\nu_{j(k_0)}(\theta)\) by \(\eta\) for large \(k_0\). Thus the pattern probability is within \(5\eta\) of its programmed value. For uniformly convergent stages we can compare directly to their limit in this last step, uniformly in \(\theta\). Each large \(k_0\) is reached on cooling and the calendar misses no stage. This proves the joint limit and the lemma.\hfill\(\square\)

\Needspace{4.5\baselineskip}\subsection{A fixed entropy gap and undecidable convergence}\label{sec:endpoints}

Choose the rectangle samplers of \hyperref[sec:2]{Section~2} with limiting sign entropy densities \(h_+>h_-\) for the product and compressed laws respectively. For \(0<\epsilon\le1-a/b\) choose their difference greater than \(1-a/b-\epsilon\). On a used rectangle take the product sampler when the command \(Y\) at its lower left is positive, and the compressed sampler otherwise. The private index is independent of the controller. The reference always takes the product sampler. Conditioning on commands, clocks and marks proves agreement on the protected observations for every field.

At stage \(n\) let the command row be constant with probability \(p_n(\theta)\) of plus. For an accumulation weight \(p\), the corresponding cold sign law is the mixture of the limiting rectangle laws with these weights. The entropy density along that cooling subsequence tends to
\[
                         h_-+p(h_+-h_-).
\]
Indeed, condition on the commands, clocks and marks, retaining the randomness of the private indices. The mean conditional entropy of the preferences per site is a bounded local piece average as in \hyperref[sec:2]{Section~2}. Its limit is the displayed value by independence of the limiting command and partition. The frozen phases and marks cost \(O(N)\) bits on an \(N\)-square and the limiting constant command costs at most one bit. Thus the limiting law has this same entropy density. The emission loss tends to zero by Section~2.4. Upper semicontinuity supplies the matching upper bound. The controller realizes every accumulation value, and different weights give limiting laws with different entropies. Consequently convergence of the weights, the entropy densities and the sign laws are equivalent here.

\par\addvspace{4pt}\noindent\textbf{Encoding the input.}
Let \(I_e=(2^{-e-1},2^{-e})\) and let \(\lambda_e\) equal one on its middle half, fall linearly to zero at its ends and vanish elsewhere. At step \(j\) include only \(e\le j\). All scalar profiles below are rational piecewise linear functions with computable breakpoints. For (i) put
\[
  H_j(\theta)=\sum_{e\le j}\lambda_e(\theta)
     \mathbf 1_{\{\text{machine } e\text{ halts on input }0\text{ by simulation bound }j\}}.
\]
Set the initial value to \(H_0\). During \(j^2\le n<(j+1)^2\), \(j\ge1\), interpolate from \(H_j\) to \(H_{j+1}\) in \(j\) equal steps and hold the last value. Consecutive changes are at most \(1/j\). For fixed \(\theta\) at most one taper contributes, so the weights converge. At \(\theta_e\) the limit is precisely the halting bit. In the sloping parts intermediate entropy values are possible.

\par\addvspace{4pt}\noindent\textbf{Testing convergence.}
For (ii) fix a universal bounded simulation predicate \(R\) for which \(P(e)\equiv\exists i\,\forall r\,\exists t\,R(e,i,r,t)\) is \(\Sigma^0_3\)-complete. Let \(t\) code a proposed witness and a simulation bound. The predicate accepts when program \(e\) returns zero within this bound on the encoded triple of row \(i\), input \(r\) and proposed witness. Any decidable matrix in the definition of \(\Sigma^0_3\) can be compiled into such a program with the instance hardwired. Set
\[
 a_i(j)=\max\{d\le j:\ \forall r<d\ \exists t\le j\ R(e,i,r,t)\}.
\]
Start at zero. At step \(j\ge1\) take \(b_e(j)=2^{-i-1}\) for the least \(i\le j\) with \(a_i(j)>a_i(j-1)\), or zero if none exists. In the same interval of \(n\), rise from zero to \(\sum_{e\le j}\lambda_e b_e(j)\) in \(j\) equal steps, then return to zero in \(j\) steps. The jumps vanish uniformly.

Each counter is nondecreasing and unbounded exactly for a witnessing row. If \(i\) is the least witness, all lower counters stabilize and that row subsequently gives infinitely many peaks of height \(2^{-i-1}\) before tapering. If there is no witness, every finite initial group of counters stabilizes and the heights tend to zero. Thus at positive taper, convergence is equivalent to \(\neg P(e)\). At zero taper the weights vanish. The midpoints give hardness. For membership, a field code \((l,r)\) lies in band \(e\) precisely when \(r+1<2^{e+1}l<2(r+1)\). Thus nonconvergence has an existential pair \((e,i)\) followed by \(\forall v\,\exists t\), testing this band condition and \(R(e,i,v,t)\) together. No effective evaluation of a Gibbs entropy is required.

\Needspace{4.5\baselineskip}\subsection{Two adjacent rows}\label{sec:four}

Remove the markers. In each column take every occurrence of the consecutive phases \(0,1,2,3\), giving disjoint complete blocks. For each block prescribe a word
\[
                         b(1,a,-1,-a)
\]
with a private fair orientation \(b\). In the binary description the type bit is a flip flag, so zero means \(a=+1\) and one means \(a=-1\). To choose the types \(a\), toss an independent fair bit at each start. Pair horizontally adjacent starts at the same height precisely on the pattern \(1,0\). The pairs are disjoint. Give each unpaired block a fair type. In a pair choose the left type fairly and set the product of the types equal to the command at the left start. All group choices and orientations are independent given the matching, clocks and commands. The reference uses independent types. Elsewhere keep the clock preference. Each balanced block is realized by a column permutation as in \hyperref[sec:2]{Section~2}.

\par\addvspace{4pt}\noindent\textbf{A single line at positive temperature.}
Condition on the clocks, commands and matching. Blocks in a fixed column belong to distinct groups, so their \emph{preferred} words are independent and uniform on the four displayed possibilities. A nonvertical line visits each column at most once. Conditional even on the types, the private orientations make its covered preferences independent fair signs. Uncovered preferences agree in the two models. Summing over \(w\) in \hyperref[eq:3]{(3)} applies the same independent channel at each site in both models,
\[
 \Pr(S=p\mid p)=\frac{(1+u^2)z^p}{U_p},\qquad
 \Pr(S=-p\mid p)=\frac{2u z^{-p}}{U_p}.
\]
Both probabilities are positive, so all sixteen observed words occur on a complete block. The four-word restriction transfers to the observations only on cooling in \(I\), where the channel tends to the identity.

\par\addvspace{4pt}\noindent\textbf{A four-spin measurement.}
In the cold law put \(Z_i=\prod_{x=3i}^{3i+1} S_{x,0}S_{x,1}\). Then
\[
 \mathbb E[Z_i\mid Y]=\tfrac{3}{64}Y_{3i},\qquad
 \mathbb E[Z_0Z_k\mid Y]=(3/64)^2Y_0Y_{3k}\quad(k\ge1).
\]
At phases \(0,1,2\) a vertical pair reads \(a,-a,a\), respectively. At phase \(3\) it crosses a block boundary and the orientations make its conditional mean zero. Only aligned, matched starts contribute. The independent uniform phases agree in one of the first three positions with probability \(3/16\), and the pairing probability is \(1/4\). The intervening column prevents a group from joining distinct probes. Conditional on the matching, any type paired outside the probes is still fair, and the internal pairing tests use disjoint coins. These facts give the second identity. For the excursion program all subsequential expectations of \(Z_0\) are therefore \((3/64)(2p-1)\) for the corresponding accumulation weights \(p\). This proves the four-spin assertion in (ii).

\Needspace{4.5\baselineskip}\subsection{The memory test}\label{sec:memory}

Read a strip horizontally, one column of signs per letter. A classical source is a finite hidden Markov chain with transition emissions. A quantum source has an initial density matrix and a completely positive map in finite Kraus form for each letter, with trace-preserving sum. A word has probability equal to the trace of the state after the indicated updates. We decide existence for the following fixed physical family.

\par\addvspace{4pt}\noindent\textbf{A convergent program.}
For \(\theta\in I_e\) write \(\lambda=\lambda_e(\theta)\). Index lengths by \(j=1+\langle m,s\rangle\) using a computable pairing of nonnegative integers. Call \(j\) active if \(s\) is the last strict increase of \(\max_{i\le m}a_i\), including time zero as an initial record. If \(i\) is the least witness, exactly the \(m<i\) have last records. Without a witness every \(m\) has one. Thus the active set is finite exactly when \(P(e)\) holds.

Put independent fair signs on the undirected edges of length \(3\cdot2^j\) in the integer row. At each site independently choose at most one incident edge, with probability \(w_j=\lambda 2^{-e-j-3}\) per direction for each active \(j\). The total is less than one. Use its sign if chosen and a private fair sign otherwise. At zero taper use independent fair signs throughout.

At stage \(v\) consider only \(e,j,m,s\le v\) and test for no later record through \(v\). A nonrecord is rejected once tested. A later increase permanently disqualifies a record, and a final record stays accepted. For a window of length \(l\), couple the finite and limiting choices by reserving common intervals for every edge and using a private sign when its index is disabled. The disagreement probability is bounded uniformly in \(\theta\) by
\[
     l\sum_{e,j}2^{-e-j-2}\,
      \mathbf 1_{\{\text{stage }v\text{ and final activity differ at }(e,j)\}}.
\]
First cut off the summable tail, then wait for the finitely many retained tests to stabilize. This proves uniform convergence on fixed windows, with no computable rate required. Each stage uses only finitely many edges incident to the window. Enumeration gives rational probabilities at rational arguments, and the finite taper slopes give an effective continuity bound by the same coupling. The controller lemma applies. The sign law converges for every field in \(I\).

\par\addvspace{4pt}\noindent\textbf{Which strips have finite memory?}
For finitely many active lengths, or zero taper, a strip of any fixed height is a finite-radius function of independent, identically distributed finite column data. Store a moving window of these data to obtain a finite classical source. The reference has such a representation at every height, and the single-row law agrees with it. Classical models embed as diagonal quantum instruments. A transition \(i\to j\) emitting \(a\) with weight \(p\) gives the Kraus matrix \(\sqrt p\,|j\rangle\langle i|\) for \(a\).

If infinitely many lengths are active and \(\lambda>0\), only the two endpoints selecting the same edge can contribute to a command correlation. Hence for \(k>0\),
\[
 \mathbb E[Z_0Z_k]=
 \begin{cases}
 (3/64)^2 w_j^2 & k=2^j\text{ with }j\text{ active},\\
 0 & \text{otherwise}.
 \end{cases}
\]
Suppose the two-row law has a finite-dimensional real linear representation, with initial vector \(v\), letter maps \(E_a\) and final functional \(t\). This includes any finite quantum instrument by using real and imaginary matrix entries and the real trace. Write \(z(a,b)\) for the four-sign product on two columns. Put
\[
 U=\sum_a E_a,\qquad A=\sum_{a,b} z(a,b)E_bE_a,\qquad
 T=U^3,\quad v'=UAv,\quad f=t\circ A .
\]
Summing over the \(3k-2\) unobserved columns between probes gives
\(\mathbb E[Z_0Z_k]=f(T^{k-1}v')\).
Let \(d\) be the real dimension. For a sufficiently large active \(j\), the sequence \(f(T^iv')\) has a nonzero term at \(m=2^j-1\) preceded by \(d\) zeros. This forces \(v',Tv',\ldots,T^dv'\) to be independent. In any nontrivial relation take the largest index \(l\) with nonzero coefficient and apply \(f\circ T^{m-l}\). Only that term survives, a contradiction.

A taller strip would give a linear representation of the two rows by summing the maps over the unwanted signs. Thus at positive taper the answer is exactly \(P(e)\), and at zero taper it is always yes. For membership write the answer as \(\exists k\,\forall r\,\exists t\) with the following decidable test. For \(k=0\) check \(\theta\notin I_r\), covering zero and all dyadic endpoints. For \(k=1+\langle e,i\rangle\) check \(\theta\in I_e\) and \(R(e,i,r,t)\). This proves membership, and the fields \(h_e\) give hardness, completing (iii).

\Needspace{11\baselineskip}
\phantomsection\pdfbookmark[1]{Lean verification}{leanmap}\label{sec:lean}
\markright{Lean verification and references}
\par\addvspace{11pt}\noindent{\color{ink}\large\bfseries Lean verification}\par\nobreak
\begingroup\small\parindent=0pt
Lean represents infinite-volume laws by consistent cylinder probabilities with finite-patch Gibbs equations. See \texttt{logs/Definitions.txt} for the fields of \texttt{MagnetPair} and the controller statements. Section~3 converts the formal entropy from nats to bits. The regional converse, both five-decimal estimates and the distinction between preferred and emitted words have separate proofs.

\par\medskip
\textbf{Reproduction.} Check \texttt{sha256sum -c SHA256SUMS} and run \texttt{lake update}, \texttt{lake exe cache get} and \texttt{lake build}. Then run \texttt{lake env lean} on each of \texttt{Audit.lean}, \texttt{Statements.lean} and \texttt{Definitions.lean}. The release build used Lean 4.24.0 directly with pinned dependencies. It compiled every paper module from source in an isolated directory. Lean checks the formal statements. Their correspondence with this text requires mathematical review.

\par\endgroup\clearpage\par\medskip
\begingroup\footnotesize
\renewcommand{\arraystretch}{1.05}
\noindent\begin{tabular}{@{}p{.315\linewidth}@{\hspace{.025\linewidth}}p{.66\linewidth}@{}}
\textbf{Result}&\textbf{Lean declarations}\\[2pt]\hline
\raggedright Theorem 1. Gibbs laws and gap & \raggedright \texttt{MagneticEntropy.sharp\_gap}\hspace{.8em}\allowbreak \texttt{MagneticEntropy.FieldWitness.realization}\hspace{.8em}\allowbreak \texttt{MagneticEntropy.stationary\_column\_bound}\tabularnewline[2.3pt]
\raggedright Theorem 2. Regions, sites and adaptive records & \raggedright \texttt{MagneticEntropy.regions\_gap}\hspace{.8em}\allowbreak \texttt{MagneticEntropy.combined\_gap}\hspace{.8em}\allowbreak \texttt{MagneticEntropy.sampling\_gap}\hspace{.8em}\allowbreak \texttt{MagneticEntropy.Adaptive.records}\hspace{.8em}\allowbreak \texttt{MagneticEntropy.Strip.grid\_converse}\tabularnewline[2.3pt]
\raggedright Parity lemma and site bounds & \raggedright \texttt{MagneticEntropy.binary\_entropy\_converse}\hspace{.8em}\allowbreak \texttt{MagneticEntropy.stationary\_sampling\_converse}\hspace{.8em}\allowbreak \texttt{MagneticEntropy.quarter\_sampling}\hspace{.8em}\allowbreak \texttt{MagneticEntropy.quarter\_converse}\tabularnewline[2.3pt]
\raggedright Theorem 3. Binary spins and the boundary estimate & \raggedright \texttt{BinaryMagnet.binary\_magnet}\hspace{.8em}\allowbreak \texttt{BinaryMagnet.exponential\_boundary}\hspace{.8em}\allowbreak \texttt{BinaryMagnet.unique\_resampling}\tabularnewline[2.3pt]
\raggedright Section 3.3. Scope & \raggedright \texttt{MagneticEntropy.Scope.pair\_entropy}\hspace{.8em}\allowbreak \texttt{MagneticEntropy.Scope.all\_fields}\tabularnewline[2.3pt]
\raggedright Section 4.1. Erasure, arbitrary boundaries and physical law & \raggedright \texttt{Tape.all\_erasure}\hspace{.8em}\allowbreak \texttt{Tape.Live.fixed\_controller}\hspace{.8em}\allowbreak \texttt{Tape.Live.physical\_controller}\tabularnewline[2.3pt]
\raggedright Machine, cooling and limits & \raggedright \texttt{Tape.Script.Series.reference}\hspace{.8em}\allowbreak \texttt{Tape.Script.Blueprint.build}\hspace{.8em}\allowbreak \texttt{Tape.Script.Plant.uniform\_cooling}\hspace{.8em}\allowbreak \texttt{Tape.Script.Plant.integer\_switched\_limit}\hspace{.8em}\allowbreak \texttt{Tape.Script.Plant.integer\_strip\_limit}\tabularnewline[2.3pt]
\raggedright Section 4.2. Entropy decisions & \raggedright \texttt{Tape.Script.switched\_application}\tabularnewline[2.3pt]
\raggedright Section 4.3. Lines and four spins & \raggedright \texttt{TwoRows.Magnet.line\_at\_temperature}\hspace{.8em}\allowbreak \texttt{Tape.Script.four\_application}\hspace{.8em}\allowbreak \texttt{MagneticEntropy.all\_sixteen\_words}\tabularnewline[2.3pt]
\raggedright Section 4.4. Memory on strips & \raggedright \texttt{Tape.Script.memory\_application}\hspace{.8em}\allowbreak \texttt{Tape.Script.Plant.edge\_cooling}\hspace{.8em}\allowbreak \texttt{TwoRows.Magnet.Height.tall\_complete}\tabularnewline[2.3pt]
\hline
\end{tabular}
\endgroup

\Needspace{9\baselineskip}
\begingroup\small
\pdfbookmark[1]{References}{refs}\makeatletter\let\@mkboth\@gobbletwo\makeatother

\endgroup
\end{document}